\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm{d}}
\title{A sharp differential-delay penalty for fixed-power chiral and reciprocal wide-band heat engines}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com\\\small ORCID: 0009-0004-1291-515X}
\hypersetup{pdfauthor={Lin Tao}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For static, lossless, two-terminal wide-band heat engines, we fix both reservoirs and strictly intermediate positive generated power. With a bound \(D\) on the spectral diameter of the proper Wigner--Smith delays, the optimum electronic efficiency falls short of the ideal boxcar by \(\Theta(D^{-2})\). The lower bound applies to every differentiable unitary two-port in the calibrated basis. The matching upper bound holds both for a chiral circuit of static couplers and side levels and for a spinless time-reversal-invariant contact with two bidirectional leads and finitely many real resonant levels. Both realizations attain exactly the prescribed power. A common one-winding energy variable retains the entire energy line, including both thermal tails. The reciprocal realizing Hamiltonian is a real resonant star, not a cascade of chiral stages. Boxcar optimality and resonant-network synthesis are prior work; our result is a matching differential-delay law and exact-power construction within these specific wide-band models.
\end{abstract}

\section{Observables and claim}
Each reservoir \(i=H,C\) supplies one flux-normalized incoming mode and receives one outgoing mode. We treat a chiral circuit and a spinless reciprocal pair of bidirectional leads; their common elastic two-port observables are identical in form. The calibrated reference planes and bases fix the two-channel \(S(E)\), unitary for real energy, with elastic, number-conserving, static transport. Take \(T_H>T_C>0\), \(\mu_H<\mu_C\), \(h=2\pi\hbar\), \(\Delta\mu=\mu_C-\mu_H\), and let \(\Delta f=f_H-f_C\), \(f_i(E)=[1+\exp((E-\mu_i)/T_i)]^{-1}\). With \({\cal T}=|S_{CH}|^2\), two-port unitarity implies \(|S_{HC}|^2={\cal T}\), without assuming reciprocity. The independent injected Fermi populations and the unit incident spectral flux \(\dd E/h\) yield the net hot particle loss \(h^{-1}\int_{\mathbb R}{\cal T}\Delta f\,\dd E\); the corresponding energy loss weights the integrand by \(E\). Thus
\begin{equation}\label{eq:currents}
 P[{\cal T}]=\frac{\Delta\mu}{h}\int_{\mathbb R}{\cal T}\Delta f\,\dd E,\qquad
 J_H[{\cal T}]=\frac1h\int_{\mathbb R}(E-\mu_H){\cal T}\Delta f\,\dd E .
\end{equation}
Only convergent flux differences are used; there is no additional heat leak, drive power or unmeasured channel. The energy line is that of the ideal wide-band continuum, not a statement about unbounded physical dispersion in a material.

Define the differential proper-delay resource
\begin{equation}\label{eq:delay}
 {\cal D}(S)=\sup_{E\in\mathbb R}\bigl[\lambda_{\max}(Q_S(E))-\lambda_{\min}(Q_S(E))\bigr],
 \qquad Q_S=-i\hbar S^\dagger\partial_E S .
\end{equation}
A common scalar phase changes \(Q_S\) by a scalar, unlike independent changes of reference plane on the two rails, which are not quotiented out.

Let \(a=(T_H\mu_C-T_C\mu_H)/(T_H-T_C)\) and \(P_{\max}=\frac{\Delta\mu}{h}\int_a^\infty\Delta f\,\dd E\). Fix \(0<P_*<P_{\max}\). The ideal boxcar \({\cal T}_*=\mathbf1_{[a,b]}\) has a unique finite \(b>a\) with \(P[{\cal T}_*]=P_*\). Put \(J_*=J_H[{\cal T}_*]\), \(\eta_*=P_*/J_*\), and let \(\eta_D\) be the supremum of \(P_*/J_H\) over admissible static causal lossless devices at exactly \(P=P_*\), \({\cal D}(S)\le D\).

\begin{theorem}
For all sufficiently large \(D\) there are \(c,C>0\), independent of \(D\), such that
\[
 cD^{-2}\le\eta_*-\eta_D\le CD^{-2}.
\]
Equivalently the optimal excess heat at this power has order \(D^{-2}\). The lower bound holds even without imposing causality on a differentiable unitary response. The upper bound holds separately for the explicit lossless chiral networks and for a real spinless reciprocal wide-band contact; thus the matching order also holds when the infimum is restricted to the stated reciprocal class. No sharp coefficient is claimed.
\end{theorem}

\section{Fixed-power sign identity and lower bound}
Comparing the two affine Fermi exponents gives a unique sign change of \(\Delta f\) at \(a>\mu_C\), with strictly positive derivative there and \(\Delta f>0\) above it. This proves existence and uniqueness of \(b\) and \(J_*>0\). With \(\lambda=(b-\mu_H)/\Delta\mu\), put \(g(E)=h^{-1}(E-b)\Delta f(E)\). Then \(J_H-\lambda P=\int g{\cal T}\,\dd E\), with \(g<0\) precisely on \((a,b)\) and two simple zeros at the endpoints. At exact power,
\begin{equation}\label{eq:cost}
 J_H[{\cal T}]-J_*=\int_{\mathbb R}|g|\,|{\cal T}-{\cal T}_*|\,\dd E.
\end{equation}
This is the fixed-reservoir boxcar optimum \cite{Whitney}; the active edge has a linearly vanishing cost weight, not the cost of unweighted transmission mismatch.

At each energy subtract the midpoint \(q_0\) of the two eigenvalues from \(Q_S\). Since \(S'=iS Q_S/\hbar\), this subtraction changes only the instantaneous scalar phase when differentiating \(|S_{CH}|^2\). Hence
\[
 |{\cal T}'|\le(2/\hbar)|S_{CH}|\,\|Q_S-q_0I\|_{\rm op}
 \le {\cal D}(S)/\hbar.
\]
Near \(b\) one has \(|g(b+y)|\ge c_b|y|\) for a fixed \(c_b>0\). For large \(D\), take \(\ell=\hbar/(4D)\) inside this neighborhood, with \(\ell<b-a\). If \({\cal T}(b)\le1/2\), the left interval of length \(\ell\) has mismatch at least \(1/4\); otherwise the right interval does. Integrating \eqref{eq:cost} there gives \(J_H-J_*\ge c_b\ell^2/8\). The same order holds for the efficiency gap, since with \(x=J_H-J_*\ge0\) it is the increasing function \(P_*x/[J_*(J_*+x)]\).

\section{One-winding filter at exact power for the chiral circuit}
Fix \(w>0,E_c\in\mathbb R\). Map the real line once around the circle, excluding the seam, by
\begin{equation}\label{eq:phase}
 z(E)=\frac{E-E_c-iw}{E-E_c+iw}=e^{i\phi(E)},\qquad
 E(\phi)=E_c-w\cot(\phi/2),\quad 0<\phi<2\pi .
\end{equation}
Here \(\phi'=2w/[(E-E_c)^2+w^2]>0\). The interval \([a,b]\) maps to the nonwrapping arc \([\alpha,\zeta]\). The two signed weights
\[
 B(\phi)=\frac{\Delta\mu}{h}\Delta f(E(\phi))E'(\phi),\qquad
 G(\phi)=g(E(\phi))E'(\phi)
\]
are smooth periodic functions, flat at the seam. Indeed \(E\) diverges inversely with seam distance, its derivatives grow polynomially there, and \(\Delta f\) and all its derivatives decay exponentially at both ends of the energy line (the filled-sea constants cancel at negative infinity). In particular \(B(\zeta)>0\) and \(G(\zeta)=0\).

For integer \(m\ge2\), take the even positive Jackson kernel
\[
 K_m(u)=c_m\left(\frac{\sin(mu/2)}{\sin(u/2)}\right)^4 .
\]
Choose \(c_m\) to give mass one in normalized angular measure. Its trigonometric degree is \(d_m=2(m-1)\). Its unnormalized mass is of order \(m^3\), since the ratio is bounded by \(C\min(m,|u|^{-1})\) and bounded below in magnitude by \(cm\) for \(|u|\le c'/m\). Splitting the second-moment integral at \(1/m\) shows that the unnormalized second moment is \(O(m)\). Thus the normalized moment is \(O(m^{-2})\). Evenness and Taylor's inequality imply
\begin{equation}\label{eq:smooth}
 \|K_m*F-F\|_\infty\le C\|F''\|_\infty m^{-2}
\end{equation}
for smooth periodic real \(F\), with convolution in normalized angular measure.

Put \(T_m^v=K_m*\mathbf1_{[\alpha,v]}\) for \(v\) near \(\zeta\). It is a trigonometric polynomial of degree at most \(d_m\) and takes values in \([0,1]\). Its true full-line power is \(P_m(v)=\int_\alpha^v(K_m*B)(\phi)\,\dd\phi\), with ordinary \(\dd\phi\). By \eqref{eq:smooth}, \(P_m(\zeta)-P_*=O(m^{-2})\) and \(P_m'\) is positive and bounded away from zero near \(\zeta\) for large \(m\). There is therefore a \(v_m=\zeta+O(m^{-2})\) of \emph{exactly} the target power. The error of the \(G\) integral at \(v=\zeta\) is \(O(m^{-2})\); moving the endpoint to \(v_m\) changes it by \(\int_\zeta^{v_m}K_m*G\,\dd\phi=O(m^{-4})\) because \(G(\zeta)=0\), \(G\) is Lipschitz, and \eqref{eq:smooth} holds. Hence
\begin{equation}\label{eq:up}
 0\le J_H[T_m^{v_m}\circ\phi]-J_*\le C m^{-2}.
\end{equation}
This argument transfers both original currents over the whole energy line and does not approximate power or drop seam tails.

\section{Unitary factorization and a global delay budget}
For \(t=T_m^{v_m}\), Fej\'er--Riesz factorization gives polynomials \(p,r\) of degree at most \(d_m\) with \(|p|^2=t,\ |r|^2=1-t\) on the circle. Let \(u^\#(z)=z^{d_m}\overline{u(1/\bar z)}\), using this declared degree. The polynomial matrix
\begin{equation}\label{eq:matrix}
 S_m(z)=\begin{pmatrix}r(z)&-p^\#(z)\\p(z)&r^\#(z)\end{pmatrix}
\end{equation}
is unitary on the circle with determinant \(z^{d_m}\), by \(u^\#=z^{d_m}\bar u\) there. Its desired squared transmission is \(t\).

For any such polynomial matrix of determinant \(e^{i\theta_0}z^k\), \(k>0\), choose a rank-one projection \(\Pi\) into its null space at \(z=0\). Right multiplication by \(I-\Pi+z^{-1}\Pi\) is still polynomial, since the affected columns vanish there. It preserves circle unitarity and lowers the determinant exponent by one. At exponent zero its inverse is polynomial by the adjugate formula, and is also the adjoint Laurent polynomial on the circle. Fourier uniqueness forces both to be constant. Reversing the steps gives one constant unitary and \(d_m\) factors \(I-\Pi_j+z\Pi_j\) in their appropriate order.

A factor \(F=I-\Pi+e^{i\phi(E)}\Pi\) gives \(Q_F=\hbar\phi'(E)\Pi\), between zero and \((2\hbar/w)I\). For unitary products \(Q_{AB}=B^\dagger Q_A B+Q_B\); therefore \(Q_{S_m}\) lies between zero and \((2\hbar/w)d_m I\) apart from a common transit scalar. In particular the proper-delay \emph{diameter} is bounded by \((2\hbar/w)d_m\) at all real energies. Choose \(m=\lfloor wD/(4\hbar)\rfloor+1\) for large \(D\), giving the desired upper order from \eqref{eq:up}.

\section{Chiral realization}
Take two equal-velocity right-moving rails between calibrated input and output planes, with independent incident populations from the separate reservoirs. Named outgoing rails return to the respective reservoirs. This geometry allows static magnetic routing, not sequential thermalization of one rail. On a segment, a compactly supported Hermitian potential \(V(x)\) gives \(\partial_x\psi=i(EI-V(x))\psi/(\hbar v_{\rm ch})\). Its transfer is a common transit phase times the constant rotation generated by \(V\); a fixed Hermitian logarithm realizes any required \(U(2)\). Equivalently the point transfer \(\psi(0^+)=U\psi(0^-)\) with constant unitary \(U\) preserves flux and defines a self-adjoint junction. Fixed rotations before and after a one-rail all-pass phase implement the projections in the factors.

To realize that phase, put a discrete level of energy \(E_c\) and amplitude \(d\) beside one rail, with fixed coupling \(u\). Away from the contact the Hamiltonian is \(-i\hbar v_{\rm ch}\partial_x\). At \(x=0\) use the centered junction with domain \(H^1\) on each half-line and
\[
 -i\hbar v_{\rm ch}(\psi_+-\psi_-)+ud=0,\qquad
 (H\psi)_{\rm dot}=E_c d+u^*(\psi_++\psi_-)/2.
\]
The chiral boundary form is \(i\hbar v_{\rm ch}(\bar\psi_+\xi_+-\bar\psi_-\xi_-)\); resolving it into jumps and averages cancels the dot coupling form by the domain relation. The adjoint test with arbitrary average and dot amplitude recovers the same relation and dot action, proving self-adjointness. At energy \(E\) use also \((E-E_c)d=u^*(\psi_++\psi_-)/2\). Eliminating \(d\) gives exactly the phase \eqref{eq:phase} with \(w=|u|^2/(2\hbar v_{\rm ch})\), never singular on the real line and equal to \(-1\) at \(E=E_c\). Its lower-half-plane pole represents the identity impulse plus a decaying retarded exponential in the \(e^{-iEt/\hbar}\) convention. This is a passive static contact with no lost channel. Finite ordered cascades of these factors are exact: interstage propagation has no backward channel, and equal transit lengths on both rails add just a common scalar delay. Thus the construction is not merely pointwise completion of a transmission probability.

\section{A reciprocal amplitude filter at exact power}
The chiral circuit above uses a positive transmission polynomial and its ordinary paraunitary completion. Reciprocity needs a different completion. Use the same one-winding variable \eqref{eq:phase}, domain, weights \(B,G\), and nonnegative Jackson kernel as above. In this section write \(\chi_\gamma=\mathbf1_{[\alpha,\gamma]}\) for \(\gamma\) near \(\zeta\), and use the \emph{amplitude} \(q_m^\gamma=K_m*\chi_\gamma\), so the transmission will be \(T_m^\gamma=(q_m^\gamma)^2\). This polynomial \(q_m^\gamma\) is real on the circle, between zero and one, and of degree at most \(d_m\). For a binary target \(\chi\) and \(0\le q\le1\), \(|q^2-\chi|\le2|q-\chi|\). An arc and its translate by \(u\) differ on a set of length at most \(C|u|\), and the first absolute moment of \(K_m\) is \(O(m^{-1})\) by its second-moment bound. It follows uniformly in \(\gamma\) that
\[
 \int |T_m^\gamma-\chi_\gamma|\,\dd\phi=O(m^{-1}),\qquad
 P[T_m^\gamma\circ\phi]=P[\chi_\gamma\circ\phi]+O(m^{-1}).
\]
Here the ideal endpoint derivative is \(B(\gamma)>c>0\) in a fixed neighborhood of \(\zeta\). The continuous smoothed power therefore brackets \(P_*\) at \(\zeta\pm C_0/m\) for large fixed \(C_0\), giving an endpoint \(\gamma_m=\zeta+O(m^{-1})\) with exactly the prescribed power. No monotonicity of the squared-amplitude power map is needed.

The \(|G|\)-weighted error is smaller: the symmetric difference of the translated \(\chi_{\gamma_m}\) with \(\chi_\zeta\) is contained in circular neighborhoods of the original endpoints of radius \(r_u=|u|+|\gamma_m-\zeta|\). Translating changes membership only where the endpoints pass, and moving the right endpoint contributes only its own swept interval. Since \(G\) is Lipschitz and zero at both endpoints, the weighted measure of these neighborhoods is \(O(r_u^2)\) (for large radii use a fixed global bound). Averaging over \(u\) and using the binary-target inequality gives
\begin{equation}\label{eq:recipcost}
 \int |G|\,|T_m^{\gamma_m}-\chi_\zeta|\,\dd\phi
 \le C\!\left(\int u^2 K_m(u)\frac{\dd u}{2\pi}+|\gamma_m-\zeta|^2\right)=O(m^{-2}).
\end{equation}
By \eqref{eq:cost} this is the excess heat at exactly \(P_*\).

Suppress \(m,\gamma_m\), regard \(q\) as a Laurent polynomial, and set \(p(z)=z^{d_m}q(z)\) of declared degree \(n=2d_m=4(m-1)\). Use degree \(n\) for the reversal in this section. Reality of \(q\) gives \(p^\#=p\). With a Fej\'er--Riesz factor \(r\) of \(1-q^2\) form
\begin{equation}\label{eq:symmetric}
 \widehat S(z)=\begin{pmatrix} r(z)&p(z)\\ p(z)&-r^\#(z)\end{pmatrix}.
\end{equation}
The rows are orthonormal on the circle since \(p=z^n\bar p\), \(r^\#=z^n\bar r\), and \(|r|^2+q^2=1\). The determinant is \(-z^n\), the matrix is identically symmetric, and its transmission is \(q^2\). The peeling computation used for \eqref{eq:matrix} applies to \eqref{eq:symmetric} as an \emph{algebraic delay estimate}; it need not be a sequence of reciprocal components. It gives \(0\le Q_{\widehat S(z(E))}\le(2\hbar n/w)I\) and hence \({\cal D}\le8\hbar(m-1)/w\). With \(m=\lfloor wD/(8\hbar)\rfloor+1\), this gives the required bound and \eqref{eq:recipcost} has order \(D^{-2}\). The heat and efficiency estimates will follow once this symmetric matrix is realized by a reciprocal Hamiltonian.

\section{A real self-adjoint reciprocal contact}
Multiply \(\widehat S(z(E))\) by a fixed scalar phase to obtain \(S(E)\) for which \(I+S(\infty)\) is invertible. At most two phases are excluded; this adjustment changes neither \({\cal T}\) nor \(Q\). The map \(z\) sends the upper half-plane into the disk. The maximum principle applied to scalar matrix elements gives contractivity of \(S\) there. If \(S(E_0)v=-v\) for a unit vector at an interior point, the maximum principle on \(v^\dagger S(E)v\) and contractivity force \(S(E)v=-v\) everywhere, contradicting the choice at infinity. Thus the rational reaction matrix
\[
 K(E)=-i(I-S(E))(I+S(E))^{-1}
\]
is analytic in the upper half-plane and bounded at infinity. It is symmetric, real on the real axis where finite, and satisfies
\[
 \operatorname{Im}K=-(I+S)^{-\dagger}(I-S^\dagger S)(I+S)^{-1}\le0
\]
in the upper half-plane. Schwarz reflection leaves only real poles. At a real pole with order \(j\), test the real symmetric leading coefficient against a real vector for which it is nonzero. If \(j\ge2\), approaching on upper-half-plane rays changes the sign of the leading imaginary part, impossible by the displayed inequality. Thus poles are simple; approaching from directly above shows each residue is positive semidefinite. Consequently
\begin{equation}\label{eq:reaction}
 K(E)=K_\infty+W^{\mathsf T}(E-H_{\rm d})^{-1}W.
\end{equation}
Here \(K_\infty\) is real symmetric, \(H_{\rm d}=\bigoplus_e e\,I_{\operatorname{rank}R_e}\) lists the real poles \(e\), and the real matrix \(W\) stacks \(W_e\) with \(R_e=W_e^{\mathsf T}W_e\) and independent rows in each block. Boundedness at infinity leaves no linear term. These poles are closed-level energies, not scattering poles on the real axis.

Use two bidirectional half-line leads \(x\ge0\) of speed \(v>0\), grouped into outgoing and incoming two-component fields \(\psi_{\rm out},\psi_{\rm in}\) with open action \(-i\hbar v\,\operatorname{diag}(I_2,-I_2)\partial_x\). With traces \(b,a\) at the contact set \(\xi=b+a,\ \eta=i(b-a),\ c_0=\sqrt{\hbar v/2}\). There is also a finite internal vector \(u\). Its Hamiltonian action is \(H_{\rm d}u+c_0W\xi\), and the domain consists of \(H^1\) lead functions and internal vectors obeying
\begin{equation}\label{eq:domain}
 \eta=K_\infty\xi+c_0^{-1}W^{\mathsf T}u.
\end{equation}
The spatial \(L^2\) norm plus the internal Euclidean norm is the Hilbert norm. For a pairing linear in the second argument the lead boundary form is
\(i\hbar v(b^\dagger b'-a^\dagger a')=(\hbar v/2)(\xi^\dagger\eta'-\eta^\dagger\xi')\);
substitution cancels the internal coupling form \(c_0(u^\dagger W\xi'-\xi^\dagger W^{\mathsf T}u')\). The domain is dense since smooth interior tests approximate all open-lead \(L^2\) vectors and prescribed boundary values can be attained by arbitrarily short trace profiles with arbitrarily small \(L^2\) norms. For the adjoint, interior tests give \(H^1\) on each half-line and the same differential expression. In the boundary pairing, \(\xi\) and \(u\) for the test vector are independently prescribable. Matching their coefficients forces the same internal action and \eqref{eq:domain}, proving self-adjointness. Complex conjugation followed by exchange of incoming and outgoing components \emph{within each lead}, together with conjugation on the internal component, sends \(\xi,\eta,u\) to their conjugates. The real matrices and velocity reversal make this antiunitary square to one and commute with the operator. This is a spinless time-reversal-reciprocal realization on bidirectional leads.

For real energies away from \(H_{\rm d}\)'s finite spectrum, solve \((E-H_{\rm d})u=c_0W\xi\). Then \eqref{eq:domain} becomes \(\eta=K(E)\xi\), or \(b=(I-iK)(I+iK)^{-1}a=S(E)a\). Equal speeds give the same matrix in flux-normalized amplitudes. At an internal energy the stationary problem is a square finite system for \(b,u\). With zero incident \(a\), conservation of the real-energy boundary flux forces \(b=0\), leaving \(u\in\ker(E-H_{\rm d})\cap\ker W^{\mathsf T}=\{0\}\) by the full row ranks. It is therefore invertible also at these energies, and the scattering matrix agrees there by continuity with \eqref{eq:symmetric} times its scalar phase. An \(L^2\) eigenfunction would have zero open-lead amplitude, since real-energy lead solutions are oscillatory, and is ruled out by the same test. The rational response has no upper-half-plane poles, is bounded at infinity, and is unitary at every real energy. In the \(e^{-iEt/\hbar}\) convention it is a constant instantaneous response plus decaying causal terms from its lower-half-plane poles, with polynomial time factors for multiple poles. The displayed elastic two-reservoir model has no loss channel. Equations \eqref{eq:recipcost} and \eqref{eq:domain} complete the reciprocal attainment without an omitted real energy or any actual chiral factors in this realization.

\section{Precedents and scope}
Whitney \cite[Fig.~5 and concluding discussion]{Whitney} already proposes a quantum-dot chain approaching the ideal fixed-power boxcar. Chrirou--El Allati--Whitney \cite{Chrirou} compare step and Lorentzian \emph{transmissions}; the individual side resonance here supplies an all-pass \emph{phase}. Passive paraunitary synthesis is established \cite{Jinguji}, and Ji et al.\ give a chiral interferometer precedent \cite{Ji}. Yin \cite[Sec.~IV, Fig.~4, Eq.~(52) at \(V=0\); Eq.~(53) at \(\xi=0\)]{Yin} provides the static single-level side-coupled scattering precedent. For the reciprocal construction, Cameron \cite{Cameron} gives the real transversal resonator topology with port couplings and a direct path in passive filter synthesis; Christiansen--Zworski \cite[Sec.~1, Eqs.~(1.3)--(1.7)]{CZ} give a precise Mahaux--Weidenm\"uller resonant scattering framework for waveguides. We solve the particular electronic wide-band contact directly, not an exact constant-coupling finite truncation of a general waveguide. Neither reciprocal resonator synthesis nor a new efficiency exponent beyond the chiral law is claimed as the increment.

The matched delay law uses strictly intermediate exact power, known reference planes, and two ideal full-detuning-line channels. The two constructions do not imply realization in arbitrary reciprocal hardware, tight-binding or finite electronic bands, a uniform cap on fabrication parameters, dissipation or phonon channels, or a bound on total traversal or apparatus resources. They are statements about specified elastic continuum models, not experiments.

\section*{AI and data disclosures}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated.

\end{document}